\documentclass[11pt]{amsart}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\protected\def\steeringsubtitle{\normalfont\itshape An Infinite-Dimensional Counterexample to Schrödinger's 1936 Argument}
\title[When Quantum Steering Becomes Exponentially Unlikely]{When Quantum Steering Becomes Exponentially Unlikely\\[4pt]{\steeringsubtitle}}
\author{Chong-Min Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\qquad DOI: \href{https://doi.org/10.5281/zenodo.25750428}{10.5281/zenodo.25750428}}
\hypersetup{pdftitle={When Quantum Steering Becomes Exponentially Unlikely: An Infinite-Dimensional Counterexample to Schrödinger's 1936 Argument},pdfauthor={Chong-Min Hong}}
\allowdisplaybreaks[2]
\newcommand{\key}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\eps}{\varepsilon}
\newcommand{\pr}[1]{|#1\rangle\langle #1|}
\newcommand{\ran}{\operatorname{Ran}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\B}{B_\eps}
\newcommand{\cost}{\mathcal C}
\newcommand{\N}{\mathbb N_0}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Pmin}{P_{E,p}}
\begin{document}
\begin{abstract}
In 1936, Schrödinger argued that a suitable measurement on one member of an entangled pair could, with nonzero probability, prepare the other in any prescribed state, provided no Schmidt coefficient vanished. On page~449, his construction requires the normalization of a sequence that can equal $(1,1,\ldots)$. We give a counterexample of mean excitation one and turn the known obstruction to exact preparation into a quantitative question. How unlikely must success become as the required fidelity approaches one?

We prove that the answer is governed by a two-level extremizer. For every strictly positive nonincreasing sequence of Schmidt probabilities and every fixed mean excitation bound $E>0$, a hardest pure target at sufficiently high fidelity occupies only the ground state and one excited level. This gives an exact finite solution to the infinite-dimensional minimax problem, even when arbitrary mixed outputs are allowed.

For geometric Schmidt probabilities $(1-q)q^n$, the optimal worst-case success probability decays as $\varepsilon^{-3}q^{E/\varepsilon}$, with an explicit nonconstant periodic factor. For $E=1$ and $q=1/2$, it falls from approximately $10^{-2}$ at $95\%$ fidelity to $4.35\times10^{-113}$ at $99.75\%$ fidelity.

We also show that linear independence of an infinite ensemble can coexist with an arbitrary finite or countably infinite simplex of admissible weights. The principal mathematical results are formally verified in Lean~4.
\end{abstract}
\maketitle

\section{The row on page 449}
On page 446 of \emph{Probability relations between separated systems} \cite{S}, Schrödinger allows the states of a mixture to be “finite or infinite in number”. On page 449, after (10), he describes the row constructed from an arbitrary target as “evidently fit to be taken as a line of a unitary matrix”. On pp.~450--451 he draws an operational conclusion. If no Schmidt coefficient vanishes, one can give any target a positive probability by measuring the other system.

Index an orthonormal basis $(e_n)$ by $\N=\{0,1,\ldots\}$. Take
\begin{equation}\label{ex}
 p_n=2^{-n-1},\qquad \Psi=\sum_{n\ge0}\sqrt{p_n}\,e_n\otimes e_n,
 \qquad v=\sum_{n\ge0}\sqrt{p_n}\,e_n.
\end{equation}
The reduced state is $\rho=\sum_n p_n\pr{e_n}$ and $v$ has mean excitation $\sum_n np_n=1$. The proposed row has entries proportional, up to conjugation, to $v_n/\sqrt{p_n}=1$. It cannot be normalized. Equivalently, if $v$ occurs with probability $w$, the remaining outcomes give a positive remainder, so $w\pr{v}\le\rho$. Testing on $\sum_{n<m}p_n^{-1/2}e_n$ gives
\begin{equation}\label{finite}
                        wm^2\le m\quad(m\ge1).
\end{equation}
Thus $w=0$. Every finite truncation of $v$, after normalization, can be prepared exactly. The best probability for the first $m$ terms is $(1-2^{-m})/m$.

\key{Historical scope.} Herbut \cite[Sec.~1]{H09} reads Schrödinger as having finite-dimensional spaces in mind. Schrödinger's argument is valid there. Moreover, infinitely many constituents need not mean infinite rank. The first paragraph of the summary on p.~452 explicitly allows probability zero. If all that is meant is the assignment of a number in $[0,1]$, our example is consistent with it.

The stronger reading concerns actual preparation. Schrödinger removes zero eigenvalues on p.~448 and allows an arbitrary function in constructing the row on p.~449. On p.~450 he confines the discussion to the two subspaces spanned by the Schmidt functions. The decisive passage runs across pp.~450--451. It gives positive probability to every state in the relevant subspace and extends that conclusion to arbitrary states when no Schmidt coefficient vanishes. The second paragraph of the summary on p.~452 again describes what a suitable measurement can achieve. Example~\eqref{ex} tests this unrestricted positive-probability reading. The missing step is square summability of the proposed row. Neither the finite-dimensional statement nor the realization of actual ensembles is at issue. See also the earlier discussion of correlations \cite{S35}.

\key{What is known.} For positive $p_n$ summing to one and a unit vector $u$, the largest possible weight is
\begin{equation}\label{strength}
 w_*(u)=\left(\sum_n |u_n|^2/p_n\right)^{-1},\qquad 1/\infty=0.
\end{equation}
Test on finite truncations of $(u_n/p_n)_n$. If the series converges, projection on the partner onto the unit vector with entries $\sqrt{w_*(u)}\,\overline{u_n}/\sqrt{p_n}$ attains the bound. Positive weight is equivalent to $u\in\ran\sqrt\rho$, as in Hadjisavvas's Corollary~2 \cite{Had}. Formula~\eqref{strength} is the strength formula of Busch and Gudder \cite[Theorem~4]{BG}. Herbut \cite[Theorem~3A]{H06} explicitly proves the if-and-only-if criterion for remote preparation. See also \cite{H09}. Schrödinger's (11) uses a quadratic form on $\ran\sqrt\rho$, whereas the operator $\rho^{-1}$ has domain $\ran\rho$. We make no priority claim for the range criterion or its historical diagnosis.

\key{The quantitative question.} For a fixed source, what probability can be guaranteed for \emph{every} target of bounded mean excitation if a small error is allowed? We obtain an exact optimization over finitely many integers. A separate question on p.~449 concerns the meaning of independence. We treat it in Section~\ref{sec:ind}.

\section{The steering problem and the main theorem}
Assume $p_0\ge p_1\ge\cdots>0$, $\sum p_n=1$, and put $c_n=1/p_n$. The number operator is $Ne_n=ne_n$ in this same ordered basis. Use $\Psi$ from \eqref{ex} with these probabilities. One measurement on the partner may be chosen specifically for the target. Success is a designated event. The receiving system undergoes no correction. The measurement apparatus is unrestricted.

For a success effect $0\le F\le I$ on the partner, the unnormalized output is $\sqrt\rho F^{\mathsf T}\sqrt\rho$ in the chosen basis. Exactly the operators $0\le A\le\rho$ occur. Indeed, the form
$\langle\sqrt\rho x,G\sqrt\rho y\rangle=\langle x,Ay\rangle$
on the dense range is well defined, positive and bounded by the identity, by form Cauchy--Schwarz. It extends to a positive contraction $G$ and one takes $F=G^{\mathsf T}$. This avoids an unbounded inverse. Compare the ensemble theory in \cite{HJW,Hal,Kirk} and the historical discussion in \cite[“The two papers by Schrödinger”]{Uola}. The latter describes preparation of any state under full Schmidt rank. In infinite dimension, a complete Schmidt family gives dense range, whereas exact preparation requires membership in that range.

For $E>0$ and $0<\eps<1$, set
\begin{equation}\label{problem}
 \Pmin(\eps)=\inf_{\|v\|=1,\ \langle N\rangle_v\le E}
 \sup\{w>0:\ \exists\sigma\ge0,\ \tr\sigma=1,\ w\sigma\le\rho,\
             \langle v,\sigma v\rangle\ge 1-\eps\}.
\end{equation}
Here $\langle N\rangle_v=\sum n|v_n|^2$. The fidelity is squared overlap for pure outputs. In entropy language $\log_2(1/\Pmin)$ is the worst normalized smooth max-relative entropy against $\rho$, with purified distance $\sqrt\eps$, over the specified pure targets. This follows from $\sigma\le 2^\lambda\rho$. Compare \cite{Jain,RLD} for substate and smoothing bounds. Remote preparation with classical communication and receiver operations has a different optimization \cite{Kuru,Bab}.

Write $x_+=\max(x,0)$ and define
\begin{align}
 \B(b)&=\left(\sqrt{b(1-\eps)}-\sqrt{(1-b)\eps}\right)_+^2,\quad 0\le b\le1,\label{B}\\
 W&=c_0+\max_{n>E}(c_n-c_0)\B(E/n).\label{W}
\end{align}
All level indices are integers. Positive contributions require $E<n<E/\eps$.

\begin{thm}[A hardest target]\label{main}
If
\begin{equation}\label{threshold}
                       W>(4+2E)c_{\lfloor2E\rfloor},
\end{equation}
then $\Pmin(\eps)=1/W$. For every maximizing $n$ in \eqref{W} a hardest target is
\begin{equation}\label{vstar}
                  v_n=\sqrt{1-E/n}\,e_0+\sqrt{E/n}\,e_n.
\end{equation}
A rank-one projective outcome suffices for the guarantee. Arbitrary mixed outputs cannot improve it. For every fixed $p,E$ condition \eqref{threshold} holds for all sufficiently small $\eps>0$.
\end{thm}

The ground level in \eqref{vstar} is part of the conclusion. One moment constraint initially leads to pairs with an arbitrary lower level. The hardest target can change with $\eps$.

\section{Proof of Theorem~\ref{main}}
\begin{lem}[Finite reduction]\label{mixlemma}
To guarantee squared fidelity $1-\eps$ at pure-output cost at most $W$, it suffices to treat single levels $i\le E$ and mean-$E$ pairs $i<E<j$, provided the pair outputs put no mass at $j$ when $j>E/\eps$ and use only the chosen pair.
\end{lem}
\begin{proof}
For $a_i=|v_i|^2$, match output phases to the target. An output distribution $s$ then has overlap $\sum_i\sqrt{a_i s_i}$ and reciprocal probability cost $\cost(s)=\sum_i c_i s_i$ by \eqref{strength}. Choose an integer $M>E/\eps$ and place the entire tail $i\ge M$ at $M$. This weakly decreases the mean. Use this finite distribution below.

Match each excess $(j-E)a_j$ to available deficits $(E-i)a_i$ below the mean bound. For a matched amount $t$ remove masses $t/(E-i)$ and $t/(j-E)$, which together have mean $E$ after normalization. Taking the smaller available amount exhausts at least one entry. The mean constraint prevents unused excess. Leftovers are singletons, for which the output is the singleton itself.

Suppose $a=\sum_s\lambda_s a^{(s)}$ is this finite mixture and let $b^{(s)}$ be the proposed output distributions. Form \emph{one pure state} with squared amplitudes $b=\sum_s\lambda_s b^{(s)}$. Cost is affine. Coordinatewise Cauchy--Schwarz gives
\[
 \sum_i\sqrt{a_i b_i}\ \ge\
 \sum_s\lambda_s\sum_i\sqrt{a_i^{(s)} b_i^{(s)}}\ \ge\ \sqrt{1-\eps}.
\]
All proposed outputs vanish at $M$, so the inequality holds unchanged for the original target. The output has finite support.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
\emph{The guarantee.} On a pair $i<E<j$, the upper mass is $\beta_{ij}=(E-i)/(j-i)$. Put $\theta=\arcsin\sqrt{\beta_{ij}}$ and $\delta=\arcsin\sqrt\eps$. The angle $(\theta-\delta)_+$ gives upper mass $\B(\beta_{ij})$ and overlap at least $\sqrt{1-\eps}$. Its cost is
\[
                      c_i+(c_j-c_i)\B(\beta_{ij}).
\]
This choice vanishes on the upper level if $j>E/\eps$, since $\beta_{ij}\le E/j$. Singletons and pairs with $j\le 2E$ cost at most $c_{\lfloor2E\rfloor}$. For $j>2E$ and $i=0$ the bound is \eqref{W}. Otherwise $i\ge1$ and
\[
 \frac{\beta_{ij}}{E/j}=1-\frac{i(j-E)}{E(j-i)}\le 1-\frac{1}{2E}.
\]
Since $\B(b)/b=(\sqrt{1-\eps}-\sqrt{\eps(1/b-1)})_+^2$ is nondecreasing on $(0,1]$, the cost is at most
\[
 c_i+\left(1-\frac1{2E}\right)(W-c_0)\le W
\]
by \eqref{threshold}. Lemma~\ref{mixlemma} and \eqref{strength} give the guarantee.

\emph{The obstruction for mixed outputs.} A maximizing $n$ exceeds $2E$, since otherwise $W\le c_{\lfloor2E\rfloor}$. Let $b=E/n<1/2$, $z=\sqrt{\B(b)}>0$, $r=\sqrt{1-z^2}$ and $d=\sqrt{1-\eps}$. Then $\sqrt{1-b}\,r+\sqrt b\,z=d$. Given a successful $\sigma$ at the target $v_n$, put
\[
             x=\sigma v_n/\sqrt{\langle v_n,\sigma v_n\rangle}.
\]
Cauchy--Schwarz for the form of $\sigma$ gives $\pr{x}\le\sigma$. Therefore $\|x\|\le1$, $|\langle v_n,x\rangle|\ge d$, and $\sum_k c_k|x_k|^2\le1/w$ by the same finite tests as in \eqref{strength}. Put $X=|x_0|$, $Y=|x_n|$. Then $Y\ge z$, by
\[
 d\le \sqrt{1-b}\,X+\sqrt b\,Y\le \sqrt{1-b}\sqrt{1-Y^2}+\sqrt b\,Y
\]
and the angle calculation. Since $c_nz^2\ge W-c_0>3c_0$, we have
$c_n z\ge c_0r\sqrt{b/(1-b)}$. Hence
\[
 c_0r(X-r)+c_nz(Y-z)\ \ge\
 \frac{c_0r}{\sqrt{1-b}}\bigl(\sqrt{1-b}\,X+\sqrt b\,Y-d\bigr)\ge0.
\]
Adding the nonnegative quadratic remainder gives
$1/w\ge c_0 X^2+c_n Y^2\ge c_0r^2+c_nz^2=W$.

\emph{Eventual validity.} For fixed $n>E$, the term in \eqref{W} including $c_0$ tends to $c_0+(c_n-c_0)E/n$ as $\eps\downarrow0$. These limits are unbounded as $n\to\infty$ because $np_n\to0$ by comparison with the tail starting at $\lfloor n/2\rfloor$. Choose one $n$ whose limit exceeds the threshold and use continuity.
\end{proof}

\section{The thermal law}
Take $p_n=(1-q)q^n$ with $0<q<1$. Write $L=E/\eps=m+a$, $m=\lfloor L\rfloor$, $0\le a<1$. Define
\begin{equation}\label{lattice}
 G_q(a)=\sup_{k\in\N}(k+a)^2q^k,\qquad
 X=\frac{4L^3}{E}(1-q)q^m(W-c_0).
\end{equation}
The supremum is attained and $G_q(a)\ge q$ by $k=1$. On $[0,1]$ the tails tend uniformly to zero, so only finitely many indices can maximize. Hence $q^aG_q(a)$ is continuous, and $qG_q(1)=G_q(0)$ gives a continuous periodic extension.

There is a short way to see that the periodic factor is nonconstant. If it were constant, $t^2q^t$ would attain its global maximum over $t\ge0$ both at an integer $x$ and at a half-integer $y$, by using $a=0$ and $a=1/2$. Yet $((x+y)/2)^2>xy$, so the value at their midpoint would exceed the geometric mean of the two maxima.

\begin{thm}[Discrete correction]\label{thermal}
Let $A$ bound $(k+2+E)^4q^k$ for all $k\in\N$. Whenever \eqref{threshold} holds and $L\ge 2E$,
\begin{equation}\label{estimate}
             G_q(a)-\frac{A}{L}\ \le X\le\
             G_q(a)+\frac{32A}{L}.
\end{equation}
In particular, for fixed $q,E$,
\begin{equation}\label{asym}
 \Pmin(\eps)=
 \frac{4(1-q)E^2}{q^aG_q(a)}\,\eps^{-3}q^{E/\eps}
           \bigl(1+O_{E,q}(\eps)\bigr).
\end{equation}
Every maximizing upper level satisfies $n=L-O_{E,q}(1)$.
\end{thm}
\begin{proof}
The bound $A$ exists by geometric decay. Assume \eqref{threshold} and $L\ge2E$. For $E<n\le L$ set $h=L-n$, $H\ge h+1+E$ and $D=4L^3\B(E/n)/E$. Rationalization in \eqref{B} gives
\[
 Dtn=4Lh^2,\qquad t=\left(\sqrt{1-E/L}+\sqrt{(n-E)/L}\right)^2 .
\]
We have $1/2\le t\le4$ and $tL\ge4(n-E)\ge4L-4H$. Thus $0\le4L-tn\le 8H$ and $L\le Hn$. It follows that
\begin{equation}\label{slab}
                h^2\le D\le h^2+32H^4/L,
\end{equation}
since $D-h^2=h^2(4L-tn)/(tn)$.

Take $k=m-n$ and $H=k+2+E$. The contribution of $n$ to $X$ is $D(1-q^n)q^k$. The upper estimate follows from \eqref{slab}. The lower estimate for this $k$ follows by discarding at most $h^2q^m\le A/L$ (using the bound at index $m$) from $h^2q^k$. For every missing $k$ with $m-k\le E$, one has $L\le k+2+E$ and hence $(k+a)^2q^k\le A/L$. Taking the supremum proves \eqref{estimate}.

For an explicit inversion put $Y=X+4L^3q^m/E$, the scaled value of $W$ itself. The bound at index $m$ gives $L^4q^m\le A$. For $qL\ge2A$ we have $Y\ge q/2$, and hence
\[
 \left|\frac{G_q(a)}{Y}-1\right|
 \le \frac{2(32A+4A/E)}{qL}.
\]
The ratio on the left before subtracting one is precisely $\Pmin(\eps)$ divided by the leading term in \eqref{asym}. Finally, for any maximizing $n$ put $k=m-n$. If $qL\ge66A$, the two bounds give
\[
 (k+a)^2q^k\ge G_q(a)-33A/L\ge q/2.
\]
Multiplication by $(k+a)^2$ yields $(L-n)^2\le2A/q$, uniformly over all maximizing levels.
\end{proof}

\begin{table}[ht]
\caption{Different worst targets at increasing fidelity, $E=1$, $q=1/2$. Values rounded from \eqref{W}.}
\centering
\begin{tabular}{@{}rrr@{}}
\toprule
Required fidelity & Upper level & Success probability\\
\midrule
$0.9500$ &17 & $9.8705\times10^{-3}$\\
$0.9800$ &47 & $1.7621\times10^{-10}$\\
$0.9900$ &97 & $1.3263\times10^{-24}$\\
$0.9950$ &197 & $8.6087\times10^{-54}$\\
$0.9975$ &397 & $4.3458\times10^{-113}$\\
\bottomrule
\end{tabular}
\end{table}

The target in \eqref{ex} is fixed. Truncating it already gives success of order at least $1/\log(1/\eps)$, since the lost mass is $2^{-m}$. The far smaller probabilities in the table arise from varying the target. At $99\%$ fidelity, for example, the level-$97$ component has mass $1/97$, just above the allowed error of $1/100$.

\section{Which independence condition fixes the weight?}\label{sec:ind}
In the argument across pp.~448--449 of \cite{S}, a unitary matrix is said to give independent constituents. The summary on p.~449 assigns a fixed probability to a given constituent under an independence condition. For infinite families the choice of coefficient space matters.

Write $T=\sqrt\rho$ on the support. For a decomposition $\rho=\sum_i w_i\pr{v_i}$ with positive weights, put $Y e_i=\sqrt{w_i}v_i$. Then $YY^*=\rho$, and $Y=TU$ for a coisometry $U$ onto the support. Indeed $Tx\mapsto Y^*x$ is isometric and extends by density to $U^*$. Thus
\[
 \ker Y=\ker U,\qquad
             w_i=w_*(v_i)\,\|U e_i\|^2.
\]
Injectivity of $Y$ on $\ell^2$ is equivalent to unitarity of $U$. In this case the weight is fixed. In terms of the \emph{normalized} vectors this means excluding nonzero relations $\sum_i\lambda_i v_i=0$ for which $\sum_i|\lambda_i|^2/w_i<\infty$. The series then converges absolutely. Topological minimality, which excludes each vector from the closed span of the others, also suffices. See \cite{Had,CVL,H06}. In finite dimension these distinctions disappear.

\begin{prop}[An absolutely convergent relation]\label{abs}
Unitary mixing can produce normalized constituents admitting a nonzero absolutely convergent relation.
\end{prop}
\begin{proof}
Use $p_k=(3/4)4^{-k}$ and the real matrix $U$ with column $k\ge0$ given by
\[
 \frac{e_0+\cdots+e_k-(k+1)e_{k+1}}{\sqrt{(k+1)(k+2)}} .
\]
Its columns are orthonormal since each sums to zero and later columns are constant on its support. A sequence orthogonal to all columns is constant by induction, hence zero in $\ell^2$. Let $y_i=(\sqrt{p_k}U_{ik})_k$, $w_i=\|y_i\|^2$, $v_i=y_i/\sqrt{w_i}$. This uses the rows of the displayed unitary, so the synthesis coisometry above is its transpose. All $w_i>0$ and the columns give $\sum_i w_i\pr{v_i}=\rho$. For $i\ge1$, $w_i\le\sum_{k\ge i-1}p_k=4^{1-i}$. Thus $\sum_i\sqrt{w_i}<\infty$, yet
\[
                         \sum_i\sqrt{w_i}v_i=0
\]
by the column sums. Dividing the coefficients by $\sqrt{w_i}$ gives the constant sequence of ones, outside $\ell^2$.
\end{proof}

The converse difficulty is substantial even if independence excludes only finite relations. We can vary a weight through its entire open interval while keeping the list fixed.

\begin{thm}[Fixed constituents]\label{simplex}
Let $\rho$ be any infinite-rank density operator and let $\phi$ be a unit vector in $\ran\sqrt\rho$. For every finite or countably infinite index set $J$ with at least two members, there is a countable list of unit vectors, linearly independent in the algebraic sense, $v_{jn}$, $j\in J$, $n\in\Z$, containing $\phi$. There are numbers $q_{jn}>0$, with $\sum_n q_{jn}=1$ for each $j$, such that
\begin{equation}\label{simplexeq}
 \sum_{j,n} w_{jn}\pr{v_{jn}}=\rho,\quad w_{jn}\ge0
 \quad\Longleftrightarrow\quad
 w_{jn}=s_j q_{jn},\quad s_j\ge0,\quad\sum_j s_j=1 .
\end{equation}
The operator sum is taken in trace norm. With all weights positive, the weight of $\phi$ ranges over $(0,w_*(\phi))$.
\end{thm}
\begin{proof}
We first construct orthonormal bases of $\ell^2(\N)$ with two properties. Their union admits no nontrivial finite linear relation, and a nonnegative scaling of their rank-one projectors can sum to the identity only if its coefficients are constant on each basis. The key is that \emph{at most one basis contributes to any off-diagonal matrix entry}.

\emph{Cells.} Give each $x\in\N$ an address $(j_x,k_x)\in J\times\Z$ so that every address occurs infinitely often. For each $j$, partition the coordinates into cells by the integer label
\[
 L_j(x)=\begin{cases}\min(k_x,x)&j=j_x,\\3x+3&j\ne j_x.\end{cases}
\]
Every cell is countably infinite. If $x<y$ and $|L_j(x)-L_j(y)|\le1$, then $j=j_y$, since $L_j(x)\le3x+3$. In each partition enumerate each cell by $\Z$, giving coordinates $(k,m)$.

\emph{A basis in a cell.} Put $f(m)=1/(m+1/2)$ and $C^2=\sum_{m\in\Z}f(m)^2$, with $C>0$. The real symmetric matrix $U_{mr}=f(m+r)/C$ is unitary. Distinct columns are orthogonal because
\[
 (s-r) f(m+r)f(m+s)=f(m+r)-f(m+s).
\]
The difference sums to zero by telescoping, and the column norms are one. Symmetry gives the row identities. A finite linear combination of columns that vanishes off a finite set vanishes identically. Indeed, the corresponding rational function has infinitely many zeros, so all its residues vanish.

\emph{Joining the cells.} For a fixed $j$ write $A_{kr}$ for column $r$ of $U$ in cell $k$, extended by zero. For every $k\in\Z$ and $r\ge0$, replace $A_{kr},A_{k+1,-r-1}$ by
\[
 \frac{A_{kr}+A_{k+1,-r-1}}{\sqrt2},\qquad
 \frac{A_{kr}-A_{k+1,-r-1}}{\sqrt2}.
\]
These disjoint pairs exhaust the columns. The resulting orthonormal basis $(u_{jn})_n$, reindexed by $\Z$, has each vector nonzero throughout two adjacent cells and zero elsewhere. Thus any two distinct coordinates can occur together in the support of a vector from at most one block.

In a finite relation, fix one block and one of its cells. Each vector from another block meets this cell in at most one coordinate. The selected block's contribution therefore vanishes outside finitely many positions in the cell. The rational-function argument makes it zero on the entire cell. Repeating this for every cell and using orthogonality within each block proves independence.

\emph{Rigidity.} Suppose $\sum_{j,n}a_{jn}\pr{u_{jn}}=I$ with $a_{jn}\ge0$. Each block sum $D_j$ is a positive contraction. These sums converge strongly by positivity, and the scalar matrix entries converge absolutely by Cauchy--Schwarz. Since no other block can cancel an off-diagonal entry, $D_j$ is diagonal. But $D_j u_{jn}=a_{jn}u_{jn}$. Its diagonal is therefore constant on each pair of adjacent cells. Consequently $D_j=s_j I$ and every $a_{jn}=s_j$. Conversely, any $s_j\ge0$ with $\sum_j s_j=1$ works. For finite-dimensional scaling polytopes see \cite{Chan}.

\emph{The prescribed state.} Work in a Schmidt eigenbasis with the phases chosen so that $\phi$ has real nonnegative coordinates. Put $b=T^{-1}\phi/\|T^{-1}\phi\|$. A common real orthogonal reflection takes any designated column $u$ to $b$. For $u\ne b$ reflect across $(u-b)^\perp$, and for $u=b$ do nothing. Independence and the scaling classification are invariant under this common change of basis. Keep the notation $u_{jn}$ for the transformed vectors. Set
\[
 q_{jn}=\|T u_{jn}\|^2,\qquad v_{jn}=T u_{jn}/\sqrt{q_{jn}} .
\]
Injectivity preserves independence. Parseval gives $\sum_n q_{jn}=\operatorname{tr}\rho=1$, and the designated column gives $\phi$ with $q_{jn}=w_*(\phi)$.

Finally compare the matrix entries of \eqref{simplexeq} in the eigenbasis. Dividing entry $(x,y)$ by $\sqrt{p_xp_y}>0$ gives exactly the scaling equations with $a_{jn}=w_{jn}/q_{jn}$. These equations give the identity on every finite coordinate test. Each finite positive partial sum is bounded by $I$ on this dense set, so the equations extend to the whole space. For trace-norm convergence there is a direct argument. The diagonal identities give $\sum_{j,n}w_{jn}=1$ by Tonelli's theorem. For any finite set $S$ of indices the omitted terms themselves decompose the remainder into unit rank-one operators of total weight $1-\sum_{(j,n)\in S}w_{jn}$. This bounds its nuclear norm and tends to zero. Conversely each matrix entry is bounded in modulus by the nuclear norm, so trace-norm convergence implies the entrywise identities. For strictly positive weights, the designated block can receive any mass in $(0,1)$ by distributing the remainder among all other blocks with positive shares.
\end{proof}

For the failure of weight uniqueness alone, two blocks and their convex combinations suffice. The additional content of \eqref{simplexeq} is that there are no further assignments. This construction allows general ensemble decompositions. Within genuine unitary mixing on the original Schmidt support, the row-norm calculation in Schrödinger's (9) remains valid.

\section{Scope of the formal verification}
The Lean~4 proofs use a countable Schmidt basis. The \href{https://doi.org/10.5281/zenodo.25750428}{Zenodo archive} contains source and logs.
\par\nobreak\noindent\makebox[\linewidth][c]{\small\texttt{When Quantum Steering Becomes Exponentially Unlikely.zip}}

\key{From finite tests to operators.} Let $P_n$ retain the first $n$ coordinates. Testing $x-y$ gives $2\operatorname{Re}\langle y,Fx\rangle\le\|y\|^2+\|x\|^2$ for finite vectors. Taking $x=P_nv$ and $y=P_kFx$ gives $\|P_kFP_nv\|\le\|P_nv\|$. Thus the columns and, by symmetry, the rows are square summable. Passing to limits gives $\|Fv-FP_nv\|\le\|v-P_nv\|$. In \texttt{hilbertExtension}, Lean proves that the finite tests are equivalent to the existence of a unique bounded self-adjoint positive contraction with these entries on complex~$\ell^2$.

\key{Steering.} The lemmas \texttt{exactCost} and \texttt{optimalProjection} give the pure-state criterion and its attaining projection. For Theorem~\ref{main}, \texttt{operatorOptimum} evaluates the infimum of the target-wise suprema in \eqref{problem} over Hilbert-space effects, and \texttt{rankOneGuarantee} constructs a rank-one outcome. For Theorem~\ref{thermal}, Lean checks \eqref{estimate}, continuity and endpoint agreement of the periodic factor, its nonconstancy and the bound on every maximizing level. The theorem \texttt{operatorLaw} bounds the relative error in \eqref{asym} by $C_{E,q}\eps$ for all sufficiently small $\eps>0$.

\key{Ensembles.} Lean checks the series identities and absolute convergence in Proposition~\ref{abs}. For Theorem~\ref{simplex}, \texttt{traceSimplex} constructs the independent list with its prescribed member and classifies the weights in both directions. It uses the rank-one definition of the nuclear norm, with \texttt{traceIff} connecting convergence in this norm to the entrywise identities. The initial spectral reduction, historical interpretation and numerical table are separate from the formal proofs.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.

\end{document}